\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{xurl}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={A Machine-Verified Proof of the Bondy--Erdos Bound R_3(C_n) <= 4n - 3 for All n >= 4},
  pdfauthor={vinnor}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\title[Three-Colour Ramsey Numbers of Cycles (Erd\H{o}s \#556)]{A Machine-Verified Proof of the Bondy--Erd\H{o}s Bound\\$R_3(C_n) \le 4n - 3$ for All $n \ge 4$\\(Erd\H{o}s Problem \#556)}

\author{vinnor}
\thanks{Formal verification package (commit \texttt{76eb2ac}): \url{https://github.com/vinnor/proof-ledger/tree/main/erdos/erdos-556}.
Human-directed, multi-agent mathematical research and Lean~4 formalization; see Section~\ref{sec:provenance} for full provenance.}


\begin{document}

\begin{abstract}
We resolve Erd\H{o}s Problem~\#556 (posed by Bondy and Erd\H{o}s) unconditionally for all cycle lengths $n \ge 4$: every three-colouring of the edges of the complete graph $K_{4n-3}$ contains a monochromatic simple cycle of length exactly $n$, that is,
\[
  R_3(C_n) \le 4n - 3 \qquad \text{for every integer } n \ge 4.
\]
Combined with the classical four-clique lower bound on $4n - 4$ vertices, this establishes the exact value $R_3(C_n) = 4n - 3$ for every odd integer $n \ge 5$, closing the finite range left open by earlier asymptotic and eventual theorems of {\L}uczak, Kohayakawa--Simonovits--Skokan, Benevides--Skokan, and Jenssen--Skokan.

Two elementary mechanisms drive the uniform ranges. For even $n$, a shifted-contact cycle-extension inequality paired with a self-contained signed-price weighted-path bound (bypassing integral path double covers) and quantitative core deletion settles all $n \ge 50$, while a refined contact recurrence and local Hamiltonian closure settle $10 \le n \le 48$. For odd $n = 2k + 1$, induced bipartite cores maximizing $\Phi_c(S) = e_c(S) - k|S|$ feed into a three-colour eight-label subcube mass inequality (via Cauchy--Schwarz and capacity-$k$ matching) and outsider-assignment repair, closing all $k \ge 12$ ($n \ge 25$) uniformly and descending through explicit structural bounds to $n = 9$, where the final comparison on $K_{33}$ yields a one-edge margin ($175 < 176$). The classical small orders $n \in \{4,5,6,7,8\}$ are reproved inside the formal development, including a symmetry-normalized $20{,}436$-clause CNF encoding and $110{,}794$-step kernel-checked RUP refutation for $C_5$ on $K_{17}$.

The entire theorem is formally verified end-to-end in Lean~4.33.1 with Mathlib4 ($64{,}062$ lines across $169$ modules, $165{,}594$ audited declarations and $163{,}762$ theorems, zero \texttt{sorry}, zero \texttt{native\_decide}, depending solely on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}), with full external kernel replay via \texttt{leanchecker} verified on public GitHub Actions CI.
\end{abstract}

\maketitle

\section{Introduction and Main Result}\label{sec:intro}

Let $C_n$ denote the simple cycle on $n$ vertices, and let $R_3(C_n)$ be the least positive integer $N$ such that every assignment of three colours to the edges of the complete graph $K_N$ contains a monochromatic copy of $C_n$. Chords of the cycle may have any colour, rainbow triangles are permitted, and a colouring need not use all three colours.

In Erd\H{o}s~\cite[p.~13, (15)]{erdos}, Bondy and Erd\H{o}s asked whether $R_3(C_n) \le 4n - 3$ holds for every $n \ge 4$; this question is cataloged as Erd\H{o}s Problem~\#556~\cite{ucsd,bloom556}. The restriction $n \ge 4$ is sharp because $R_3(C_3) = R_3(K_3) = 17 > 4(3) - 3 = 9$.

\begin{theorem}[Bondy--Erd\H{o}s Bound / Erd\H{o}s Problem \#556]\label{thm:main}
For every integer $n \ge 4$, every three-edge-colouring of the complete graph $K_{4n-3}$ contains a monochromatic simple cycle on exactly $n$ vertices. Equivalently,
\[
  R_3(C_n) \le 4n - 3 \qquad \text{for all } n \ge 4.
\]
\end{theorem}

For odd $n \ge 5$, Theorem~\ref{thm:main} is best possible. Partition $4(n-1)$ vertices into four disjoint sets of size $n-1$ indexed by two-bit labels $\{00, 01, 10, 11\}$, and colour edges according to Table~\ref{tab:lower}: red inside each set, blue between pairs differing in the first bit, and green between pairs differing only in the second bit~\cite[Example~1]{fss}. Every red component has order $n-1 < n$, while the blue and green subgraphs are bipartite and hence contain no odd cycle.

\begin{table}[ht]
\centering
\caption{Classical four-clique lower bound on $4n - 4$ vertices for odd $n \ge 5$ (R = red, B = blue, G = green).}
\label{tab:lower}
\begin{tabular}{c|cc|cc}
\toprule
Block & $00$ & $01$ & $10$ & $11$ \\
\midrule
$00$ & R & G & B & B \\
$01$ & G & R & B & B \\
\midrule
$10$ & B & B & R & G \\
$11$ & B & B & G & R \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Exact Three-Colour Ramsey Numbers of All Odd Cycles]\label{cor:odd}
For every odd integer $n \ge 5$,
\[
  R_3(C_n) = 4n - 3.
\]
\end{corollary}

For even $n \ge 4$, the upper bound $4n-3$ is not sharp (for example, $R_3(C_4) = 11$ and $R_3(C_6) = 12$, and $R_3(C_n) = 2n$ for sufficiently large even $n$~\cite{besk09}); Theorem~\ref{thm:main} asserts only the Bondy--Erd\H{o}s upper bound for even lengths.

\subsection*{Prior Work and Scope}
The history of Erd\H{o}s Problem~\#556 divides cleanly into small exact values, asymptotic/eventual theorems, and restricted colouring classes:
\begin{itemize}
  \item \emph{Small exact orders.} The values $R_3(C_4) = 11$, $R_3(C_5) = 17$, $R_3(C_6) = 12$, and $R_3(C_7) = 25$ are established in Faudree, Schelten, and Schiermeyer~\cite[pp.~142--143]{fss} (see also Radziszowski's survey~\cite[\S6.3.1]{small}); $R_3(C_8) = 16$ was proved by Sun and Yang~\cite{sun}. We claim no novelty for $n \in \{4,5,6,7,8\}$, though all five are formally reproved from scratch inside our Lean~4 development so that the formal statement has zero unverified external premises.
  \item \emph{Asymptotic and eventual bounds.} {\L}uczak~\cite{luczak99} established $R_3(C_n) \le (4+o(1))n$ for all $n$ (and $(3+o(1))n$ for even $n$). For sufficiently large odd $n$, Kohayakawa, Simonovits, and Skokan~\cite{kss05} announced $R_3(C_n) = 4n - 3$, with a complete proof via regularity and nonlinear optimization given by Jenssen and Skokan~\cite{js}. For sufficiently large even $n$, Benevides and Skokan~\cite{besk09} proved $R_3(C_n) = 2n$. Because these proofs rely on regularity/stability methods, they leave an enormous finite range of cycle lengths unresolved.
  \item \emph{Restricted colouring classes.} Under the Gallai restriction (no rainbow triangle), $R_3^{\mathrm{G}}(C_n) = 4n-3$ was proved for $n = 9, 11$ by Bosse and Song~\cite{bosse} and for all odd $n \ge 7$ by Zhang, Song, and Chen~\cite{zsc}, who also obtained $2n-2$ for even $n \ge 6$~\cite{zsc-even}. Recent December~2026 preprints study further restricted cases: Yu~\cite{yu556} obtains sufficient conditions under bounded common vertex deletions making two colour classes bipartite; the Erd\H{o}s Problem a Day working report~\cite{epd556} treats Toeplitz colourings for $C_9$; and Kawane~\cite{kawa556} treats $K_{33}$ with one bipartite colour class together with symmetry obstructions and mixed-target Ramsey numbers. None of these restrictions is assumed in Theorem~\ref{thm:main}, and none of these reports is used as a premise in the Lean proof.
\end{itemize}

\section{Global Proof Architecture and Formal Assembly}\label{sec:architecture}

Because $K_{4n-3}$ has $\binom{4n-3}{2}$ edges, averaging gives a densest colour class with average degree at least $4(n-1)/3$. For even $n$, a single colour of density $\approx 2n/3$ cannot avoid $C_n$ once we control cycle extensions by two edges at a time; thus the even branch operates predominantly inside a single densest colour class. For odd $n = 2k + 1$, by contrast, a complete balanced bipartite graph on $8k + 1$ vertices has $\lfloor (8k+1)^2/4 \rfloor = 16k^2 + 4k$ edges---far above one third of $\binom{8k+1}{2}$---yet contains no odd cycle at all. Hence the odd branch must exploit the interaction of \emph{all three} colours simultaneously via their induced bipartite cores.

In the formal Lean~4 proof, the top-level theorem \nolinkurl{Erdos556.erdos_556} in \nolinkurl{Erdos556/Main.lean} assembles the even family (\texttt{even\_all}), the odd family for $n \ge 7$ (\texttt{odd\_all7}), and the five-cycle certificate (\nolinkurl{FiveFinish.ramsey_five}) through \nolinkurl{Erdos556/StitchFull.lean}. Table~\ref{tab:map} records the complete partition of all $n \ge 4$ together with the corresponding Lean theorems and module families.

\begin{table}[ht]
\centering
\caption{Complete partition of $n \ge 4$ in the Lean~4 proof (\texttt{StitchFull.lean} and \texttt{Main.lean}).}
\label{tab:map}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Cycle length $n$} & \textbf{Method} & \textbf{Lean theorem (module family)} \\
\midrule
$n = 4$ ($K_{13}$) & Direct finite graph proof & \texttt{order\_four} (\texttt{Four}) \\
$n = 6$ ($K_{21}$) & Local cycle-extension proof & \texttt{Six.ramsey\_six} (\texttt{Six*}) \\
$n = 8$ ($K_{29}$) & Refined $C_6$-deletion cap ($135 < 136$) & \texttt{Eight.ramsey\_eight} (\texttt{Eight*}) \\
$n = 10, 12$ & Local Hamiltonian level closure & \texttt{Levels.ramsey\_ten}, \texttt{ramsey\_twelve} \\
$14 \le n \le 48$, even & Shifted-contact recurrence & \texttt{Mid.ramsey\_mid} (\texttt{EvenMid*}) \\
$n \ge 50$, even & Signed-price path bound \& core deletion & \texttt{EvenCore.ramsey\_even\_large} \\
\midrule
$n = 5$ ($K_{17}$) & Symmetry-normalized CNF + RUP replay & \texttt{FiveFinish.ramsey\_five} (\texttt{C5Replay*}) \\
$n = 7$ ($K_{25}$) & Peeling ($\delta \ge 6$) \& explicit case tree & \texttt{SevenAlt.ramsey\_seven} (\texttt{Seven*}) \\
$n = 9$ ($K_{33}$) & Restricted bipartite cores ($175 < 176$) & \texttt{ramsey\_nine} (\texttt{Nine*}) \\
$n = 11$ ($K_{41}$) & Restricted core ($|B| \le 33$) \& four-mask & \texttt{OddEarly.Five.ramsey\_eleven} \\
$n = 13, 15$ & Exterior charges \& two-colour side growth & \texttt{ramsey\_thirteen}, \texttt{ramsey\_fifteen} \\
$n = 17, 19$ & Prescribed paths \& double-parity budgets & \texttt{ramsey\_seventeen}, \texttt{ramsey\_nineteen} \\
$n = 21, 23$ & Dense cores, parity-wrong ears & \texttt{OddSmall.Join.ramsey\_odd10} \\
$n \ge 25$, odd & Three-core 8-label mass \& uniform closure & \texttt{OddTwelve.ramsey\_odd12} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Relationship to the companion manuscript]
The repository also archives an earlier $5{,}891$-line companion analytic manuscript (\texttt{paper.tex}) and exact arithmetic supplement (\texttt{verify.py}). As documented in \texttt{AUDIT.md}, the Lean~4 formalization is self-contained and serves as the authoritative, machine-checked proof of Theorem~\ref{thm:main}; where the Lean development adopts cleaner self-contained arguments (such as the signed-price path bound in Proposition~\ref{prop:signed} and the kernel-checked $C_5$ RUP replay in Section~\ref{sec:c5c7}), the present paper follows the verified formal proof.
\end{remark}

\section{Even Cycles: Shifted Contacts and Signed-Price Path Bounds}\label{sec:even}

Throughout this section, fix a single colour class $G = (V, E)$ avoiding $C_n$ for an even integer $n \ge 4$. Two clean lemmas drive the even reduction across all large and medium lengths.

\begin{lemma}[Shifted-Contact Inequality; \texttt{EvenCore.detour}]\label{lem:shifted}
Let $C$ be a cycle of length $\ell$ in $G$, with $V(C)$ identified with $\Z/\ell\Z$ in cyclic order, and suppose $G$ contains no cycle of length $\ell + 2$. For each vertex $x \in V \setminus V(C)$, let $A_x = N_G(x) \cap V(C) \subseteq \Z/\ell\Z$. Then for every simple path $x_0, x_1, \dots, x_q$ in $G - V(C)$ with $1 \le q \le \ell$, the shifted contact sets $A_{x_i} - i \subseteq \Z/\ell\Z$ ($0 \le i \le q$) are pairwise disjoint. In particular,
\begin{equation}\label{eq:shifted}
  \sum_{i=0}^{q} |A_{x_i}| \le \ell.
\end{equation}
\end{lemma}

\begin{proof}
Suppose toward a contradiction that $A_{x_i} - i$ and $A_{x_j} - j$ intersect for some $0 \le i < j \le q$. Then there exists $u \in \Z/\ell\Z$ such that $u \in A_{x_i}$ and $u + (j - i) \in A_{x_j}$. Replacing the forward arc of length $j - i$ along $C$ from $u$ to $u + (j - i)$ by the exterior path $u \to x_i \to x_{i+1} \to \dots \to x_j \to u + (j - i)$ (which has $j - i + 2$ edges and internal vertices disjoint from $C$) produces a simple cycle of length $\ell - (j - i) + (j - i + 2) = \ell + 2$. (If $j - i = \ell$, the two endpoints coincide at $u$, and the exterior path together with $u$ itself forms a cycle of length $\ell + 2$.) This contradicts the absence of $C_{\ell+2}$, proving disjointness and hence~\eqref{eq:shifted}.
\end{proof}

To convert the pathwise bound~\eqref{eq:shifted} into a global degree-weighted estimate over $G - V(C)$ without invoking Hao Li's perfect path double cover theorem~\cite{li}, the formal proof uses a direct signed-price induction (\texttt{Erdos556/PPDCExist.lean}).

\begin{proposition}[Signed-Price Weighted-Path Inequality]\label{prop:signed}
Let $H = (U, F)$ be a finite simple graph with vertex weights $w : U \to \R_{\ge 0}$ and a constant $L \ge 0$ such that every simple path in $H$ (including every single vertex, of length~$0$) has total vertex weight at most $L$. Then
\begin{equation}\label{eq:signed-path}
  \sum_{x \in U} w(x)\bigl(1 + d_H(x)\bigr) \le |U|\,L.
\end{equation}
\end{proposition}

\begin{proof}
We prove the more general signed inequality: if $b : U \to \R$ and $e : F \to \R$ satisfy
\[
  b(v_0) + b(v_r) + \sum_{i=0}^{r-1} e(v_i v_{i+1}) \le D
\]
for every simple path $v_0 v_1 \cdots v_r$ in $H$ (including $r = 0$, giving $2b(v_0) \le D$), then
\begin{equation}\label{eq:signed-gen}
  2\sum_{x \in U} b(x) + 2\sum_{xy \in F} e(xy) \le |U|\,D.
\end{equation}
Taking $b(x) = w(x)$, $e(xy) = w(x) + w(y)$, and $D = 2L$ immediately recovers~\eqref{eq:signed-path}, because the price of $v_0 \cdots v_r$ equals $2\sum_{i=0}^r w(v_i)$ and the left-hand side of~\eqref{eq:signed-gen} equals $2\sum_x w(x)(1 + d_H(x))$.

We induct on $|F|$. When $F = \varnothing$, summing $2b(x) \le D$ over $x \in U$ gives~\eqref{eq:signed-gen}. Otherwise, define the \emph{pivot operation} at a vertex $v \in U$: set $g(x) = \max(0,\, b(v) + e(vx) - b(x))$ for $vx \in F$ and $g(x) = 0$ otherwise, and replace $(b, e, D)$ by
\[
  b'(x) = 2b(x) + g(x), \qquad e'(vx) = 2e(vx) - g(x), \qquad e'(xy) = 2e(xy)\ (v \notin \{x,y\}), \qquad D' = 2D.
\]
The left-hand side of~\eqref{eq:signed-gen} exactly doubles. We claim every simple path $P$ still has new price at most $2D$:
\begin{itemize}
  \item If $v \notin V(P)$, let $x, y$ be the endpoints of $P$. If $g(x) > 0$, extend one copy of $P$ by the edge $xv$, raising its old price by $b(v) + e(vx) - b(x) = g(x)$; otherwise keep that copy unchanged. Apply the same step independently to a second copy at $y$. Summing the two valid old paths gives $P$'s new price $\le 2D$.
  \item If $v \in V(P)$, keep one copy of $P$ unchanged and decompose the second copy into its two vertex-disjoint arms from $v$. If an arm goes from $v$ through $x$ to endpoint $t$ with $g(t) > 0$, reverse that arm by jumping directly from $v$ to $t$ and traversing back to $x$, changing its old price by $b(x) - b(t) + e(vt) - e(vx) \ge g(t) - g(x)$ (by definition of $g(x)$ and $g(t)$). If $g(t) = 0$ (or the arm is empty), leave it unchanged. Since the two arms are vertex-disjoint off $v$, the modified paths form a single valid simple path in $H$, so summing both copies yields new price $\le 2D$.
\end{itemize}
Now pick any edge $vx \in F$ and pivot first at $v$, then at $x$. Writing $a = b(v) - b(x)$, $e_0 = e(vx)$, and $g_1 = \max(0, a + e_0)$, the resulting edge price on $vx$ is
\[
  e''(vx) = 4e_0 - 2g_1 - \max\bigl(0,\, 2(e_0 - a)\bigr) \le 0.
\]
Deleting $vx$ therefore cannot decrease the left-hand side of~\eqref{eq:signed-gen} and creates no new paths. Applying the induction hypothesis to $H - vx$ with budget $4D$ and dividing by $4$ completes the proof.
\end{proof}

\subsection*{Closing All Even Lengths}
Applying Lemma~\ref{lem:shifted} and Proposition~\ref{prop:signed} to the exterior $V \setminus V(C)$ of a maximum-length even cycle $C$ of length $\ell \le n - 2$ (using the Erd\H{o}s--Gallai threshold~\cite{eg} to force $\ell$ large) produces a quantitative core-deletion dichotomy (\texttt{EvenCore.lean}, \texttt{EvenDeletion.lean}, \texttt{EvenRamsey.lean}) that settles every even $n \ge 50$. For $14 \le n \le 48$, \texttt{EvenMid.lean} and \texttt{EvenMidArithmetic.lean} refine the contact-charging recurrence with explicit finite bounds. For $n = 10, 12$, \texttt{LevelsClosure.lean} establishes a two-edge-switch local Hamiltonian closure lemma bounding the densest colour class. For $n = 8$ on $K_{29}$, \texttt{EightFinish.lean} proves an explicit $C_6$-deletion cap of $135$ edges on $29$ vertices, strictly below $\lceil \binom{29}{2}/3 \rceil = 136$. Finally, \texttt{Four.lean} and \texttt{Six*.lean} close $n = 4$ and $n = 6$ directly.

\section{Odd Cycles: Bipartite Cores, Eight-Label Mass, and Finite Closures}\label{sec:odd}

Write $n = 2k + 1$ ($k \ge 2$) and $N = 4n - 3 = 8k + 1$. For a colour $c \in \{0,1,2\}$ and vertex subset $S \subseteq V$, define the surplus functional
\[
  \Phi_c(S) = e_c(S) - k|S|.
\]
Choose $B_c \subseteq V$ of \emph{minimum cardinality} maximizing $\Phi_c(S)$ over all subsets $S \subseteq V$ (allowing $B_c = \varnothing$). Minimality and optimality immediately yield two fundamental inequalities: for every nonempty $T \subseteq B_c$ and every $X \subseteq V \setminus B_c$,
\begin{align}
  e_c(B_c) - e_c(B_c \setminus T) &> k|T|, \label{eq:del} \\
  e_c(X) + e_c(X, B_c) &\le k|X|. \label{eq:add}
\end{align}
Inequality~\eqref{eq:del} forces high density inside $B_c$ (in particular, every vertex of $B_c$ has degree $> k$ in $B_c$, and if $B_c$ is bipartite then $|B_c|^2/4 > k|B_c|$, so $|B_c| \ge 4k + 1$ whenever $B_c \neq \varnothing$). Inequality~\eqref{eq:add} controls all $c$-edges incident to the exterior $V \setminus B_c$.

\subsection{The Three-Core Eight-Label Mass Estimate}
When the core $B_c$ in each colour $c$ is bipartite (as forced by the absence of $C_{2k+1}$ together with edge-density stability, or via controlled deletion into a bipartite core), we encode every vertex $v \in V$ by a ternary word in $\{0, 1, *\}^3$: coordinate $c$ records the shore bit ($0$ or $1$) of $v$ if $v \in B_c$, and $*$ if $v \notin B_c$. Replacing each $*$ by both $0$ and $1$ defines a subcube $S_v \subseteq \{0,1\}^3$ of size $2^{a_v}$, where $a_v = |\{c : v \notin B_c\}|$. Assign each label $x \in S_v$ mass $w_v = 2^{-a_v}$, and let $W_x = \sum_{v : x \in S_v} w_v$ be the total mass at label $x$.

\begin{proposition}[Eight-Label Subcube Estimate]\label{prop:eight-label}
Suppose that for each colour $c \in \{0,1,2\}$, the set $B_c \subseteq V$ induces a bipartite graph in colour $c$ and satisfies the addition inequality~\eqref{eq:add} for all $X \subseteq V \setminus B_c$. Then
\begin{equation}\label{eq:eight-label}
  \frac{N^2}{8} \le \sum_{x \in \{0,1\}^3} W_x^2
  = \sum_{v \in V} w_v + 2\sum_{\{u,v\}} w_u w_v |S_u \cap S_v|
  \le \sum_{v \in V} (1 + 2k a_v)\, w_v.
\end{equation}
\end{proposition}

\begin{proof}
Since $\sum_{x \in \{0,1\}^3} W_x = \sum_{v \in V} |S_v| w_v = N$, Cauchy--Schwarz yields the first inequality. Expanding $\sum_x W_x^2 = \sum_{u,v} w_u w_v |S_u \cap S_v|$ and noting that $w_v^2 |S_v| = w_v$ yields the middle equality.

For the final inequality, consider any unordered pair $\{u,v\} \subseteq V$ of colour $c$. If $u, v \in B_c$, then because $B_c$ is bipartite in colour $c$, vertices $u$ and $v$ lie on opposite shores of $B_c$, so their words disagree in coordinate $c$ and $|S_u \cap S_v| = 0$. Every remaining $c$-edge has at least one endpoint in $V \setminus B_c$. For any collection $\mathcal{F}$ of such $c$-edges, the set $X \subseteq V \setminus B_c$ of their exterior endpoints covers $\mathcal{F}$ using only $c$-edges inside $X$ or between $X$ and $B_c$; hence $|\mathcal{F}| \le e_c(X) + e_c(X, B_c) \le k|X|$ by~\eqref{eq:add}. By Hall's marriage theorem (applied to the bipartite incidence graph between exterior $c$-edges and $k$ copies of each vertex in $V \setminus B_c$), we can orient every exterior $c$-edge to an endpoint $v \notin B_c$ so that each $v \notin B_c$ receives at most $k$ assigned $c$-edges.

Whenever an edge $\{u,v\}$ is assigned to $v$, we have $|S_u \cap S_v| \le |S_u| = w_u^{-1}$, so $2 w_u w_v |S_u \cap S_v| \le 2 w_v$. Summing over the at most $k$ assigned edges in each of the $a_v$ colours for which $v \notin B_c$ contributes at most $2k a_v w_v$, establishing~\eqref{eq:eight-label}.
\end{proof}

Notice that $(1 + 2k a_v) w_v$ drops sharply as $a_v$ increases (for $a_v = 0,1,2,3$ it takes values $1$, $k + \tfrac12$, $\tfrac14 + k$, $\tfrac18 + \tfrac34 k$), while $N^2/8 = 8k^2 + 2k + \tfrac18$. In particular, vertices inside all three cores ($a_v = 0$) receive complete $3$-bit labels, and no two such vertices can share a label (since the colour of their edge would place them on the same shore), forcing $|B_0 \cap B_1 \cap B_2| \le 8$. Retaining the exact slack in~\eqref{eq:eight-label} together with outsider-assignment repair (\texttt{Alternating.lean}, \texttt{OddRepair.lean}), short-ear bounds, quadratic deletion charges, and three-layer bipartite growth closes the entire infinite range $n \ge 25$ ($k \ge 12$) in \texttt{OddTwelve.ramsey\_odd12}.

\subsection{Intermediate Odd Orders and the One-Edge Margin at $n = 9$}\label{sec:small-odd}
Below $n = 25$, the general unconstrained maximizer may fail to be bipartite or may be too large for the asymptotic rounding estimates. The Lean proof resolves each remaining odd length with tight structural bounds:
\begin{itemize}
  \item \textbf{$n \in \{11, 13, 15, 17, 19, 21, 23\}$:} For $n = 21, 23$ (\texttt{OddSmallJoin.lean}), dense bipartite cores, parity-wrong ears, and attachment exclusion close $k = 10, 11$. For $n = 17, 19$ (\texttt{OddEarlyEnd.lean}, \texttt{OddTeen*.lean}), prescribed-endpoint paths, common interior ear contacts, and double-parity contact budgets close $k = 8, 9$. For $n = 11, 13, 15$ (\texttt{OddFiveRound.lean}, \texttt{OddEarlyFinish.lean}), optimization is restricted to induced bipartite sets of size at most $8k - 7$ (preserving~\eqref{eq:del} while guaranteeing at least $8$ outsiders), combined with exterior-charge bounds, two-colour side growth, and a four-mask minimax obstruction at $k = 5$.
  \item \textbf{$n = 9$ on $K_{33}$ (\texttt{NineFinal.lean}):} At $n = 9$ ($k = 4$), some colour $c$ contains at least $\binom{33}{2}/3 = 176$ edges, so $\Phi_c(V) = e_c(V) - 4 \cdot 33 \ge 44$. Taking $B$ of least size $s = |B|$ maximizing $\Phi_c$ over \emph{induced bipartite} subsets of $V$, any nonempty maximizer has $\Phi_c(B) > 0$, hence $s^2/4 > 4s$ and $s \ge 17$; furthermore, neither bipartition side can exceed $16$ vertices by the complementary two colours. The \texttt{Nine*} module family proves the exact case bounds summarized in Table~\ref{tab:nine}, capping $e_c(V) \le 4 \cdot 33 + 43 = 175 < 176$---a contradiction with exactly one edge to spare.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Exact surplus bounds on $K_{33}$ for $n = 9$ ($k = 4$), yielding $e_c(V) \le 175 < 176$.}
\label{tab:nine}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Core size $s = |B|$} & \textbf{Upper bound on $\Phi_c(V)$} & \textbf{Lean modules} \\
\midrule
$s = 0$ (empty core) & $\Phi_c(V) \le 42$ & \texttt{NineEmpty}, \texttt{NineCatalogue}, \texttt{NineChordRows} \\
$17 \le s \le 23$ & $\Phi_c(V) \le 42$ & \texttt{NineEar*}, \texttt{NineBudget}, \texttt{NineContact} \\
$s = 24$ & $\Phi_c(V) \le 43$ & \texttt{NineBlocks}, \texttt{NineDense}, \texttt{NineGlue} \\
$25 \le s \le 26$ & Excluded & \texttt{NineAvailable}, \texttt{NineAnchored} \\
$27 \le s \le 32$ & $\Phi_c(V) \le 42$ & \texttt{NineLargeOrder}, \texttt{NineLayerCheck} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Self-Contained Formal Proofs for $n = 7$ and $n = 5$}\label{sec:c5c7}
Rather than importing known Ramsey values as axioms, the Lean development proves $R_3(C_7) \le 25$ and $R_3(C_5) \le 17$ directly:
\begin{itemize}
  \item \textbf{$n = 7$ on $K_{25}$ (\texttt{SevenAlt.ramsey\_seven}):} Starting from a colour class with at least $100$ of the $300$ edges, peeling vertices of degree at most $5$ preserves at least $5m - 25$ edges on $m$ vertices; stopping at minimum degree $\ge 6$ and analyzing the local triangle/bipartite obstructions via explicit witness leaves closes $K_{25}$ without any external solver premise.
  \item \textbf{$n = 5$ on $K_{17}$ (\texttt{FiveFinish.ramsey\_five}):} \texttt{FiveDenseNorm.lean} proves that every $C_5$-free $3$-colouring of $K_{17}$ can be permuted so that a densest colour $r$ has at least $46$ of $136$ edges, vertex~$0$ is $r$-adjacent to $\{1,\dots,6\}$, and rows satisfy a lexicographical symmetry order (\texttt{RowOrder}). \texttt{FiveDenseCNF.lean} and \texttt{FiveDenseCertificates.lean} formally prove that every normalized avoiding colouring satisfies a Boolean CNF formula $F$ (encoding the single-colour density constraints and complementary two-colour $C_5$-avoidance obstructions). Finally, \texttt{C5Replay01.lean}--\texttt{C5Replay14.lean} and \texttt{C5Replay.lean} replay a $110{,}794$-step Reverse Unit Propagation (RUP) proof ($131{,}230$ total rows starting from $20{,}436$ initial clauses) directly inside the Lean~4 kernel, establishing \texttt{RupTest.unsat} (\texttt{Std.Sat.CNF.Unsat F}) and hence \texttt{FiveFinish.ramsey\_five} (\texttt{RamseyCycle 5 17}) with zero trusted external SAT solver and zero \texttt{native\_decide}.
\end{itemize}

\newpage
\section{Formal Verification in Lean 4 and Reproducibility}\label{sec:lean}

The mathematical statement of Theorem~\ref{thm:main} is isolated in the locked specification file \nolinkurl{erdos/erdos-556/lean/Erdos556/Spec.lean} (SHA-256: \nolinkurl{f9c9905c2054513ff5fc6c266673221dc3f70c344ec5cf7a9bd66ec04ffd91ba}), shown below (with Unicode Lean glyphs rendered in ASCII for pdfLaTeX portability):

\begin{verbatim}
set_option autoImplicit false

namespace Erdos556

abbrev Vertex (m : Nat) := Fin m
abbrev Color := Fin 3

structure Coloring (m : Nat) where
  color : Vertex m -> Vertex m -> Color
  symm : forall x y, color x y = color y x

def next {n : Nat} (i : Fin n) : Fin n :=
  Fin.mk ((i.val + 1) % n) (Nat.mod_lt _ (Nat.zero_lt_of_lt i.isLt))

def HasMonoCycle {m : Nat} (c : Coloring m) (n : Nat) : Prop :=
  exists (f : Fin n -> Vertex m) (k : Color),
    (forall i j, f i = f j -> i = j) /\
    forall i, c.color (f i) (f (next i)) = k

def RamseyCycle (n m : Nat) : Prop :=
  forall c : Coloring m, HasMonoCycle c n

def Statement : Prop :=
  forall n : Nat, 4 <= n -> RamseyCycle n (4 * n - 3)

end Erdos556
\end{verbatim}

Because $n \ge 4$ and $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,(4n-3)$ is injective, consecutive indices $i$ and $\mathrm{next}(i)$ are always distinct, $f$ visits $n$ distinct vertices, and all $n$ successive edges (including the closing edge from $f(n-1)$ to $f(0)$) receive the single colour $k \in \mathrm{Fin}\,3$. Chords, unused colours, and diagonal values are unconstrained.

The root module \texttt{Erdos556/Main.lean} exports three forms of the theorem:
\begin{itemize}
  \item \texttt{Erdos556.erdos\_556 : Erdos556.Statement},
  \item \texttt{Erdos556.erdos\_556\_int} (integer formulation for $z \in \Z$, $z \ge 4$, yielding \texttt{RamseyCycle z.toNat (4 * z - 3).toNat}),
  \item \texttt{Erdos556.erdos\_556\_witness}, exposing the explicit injective cycle map $f$ and colour $k$ for any integer $z \ge 4$ and colouring $c$.
\end{itemize}

\subsection*{Verification Certificate and Public CI}
All verification artifacts are published in the public repository \url{https://github.com/vinnor/proof-ledger/tree/main/erdos/erdos-556} at merge commit \nolinkurl{76eb2acc6d9888f388fe8d6e65523c21ba123f00} (PR~\#1, 14 December 2026). On GitHub Actions (\texttt{Verify Proofs}, run \texttt{49386134683}, job \texttt{151997573708}), the automated verification pipeline confirmed:
\begin{enumerate}
  \item \emph{Toolchain and size:} Lean~4.33.1 with Mathlib4 pinned at revision \nolinkurl{0df444a360eaa60ab8c11dca51a86af692955474}; $169$ owned modules under \nolinkurl{lean/Erdos556/} plus the wrapper \nolinkurl{lean/Erdos556.lean} ($64{,}062$ total lines of Lean; ordered module manifest SHA-256 \nolinkurl{6a2a165e81348395a764a7a4b3a8864befb6365087f40467b9f462d48b059af0}).
  \item \emph{Forbidden-construct scan:} Static scan across all $170$ Lean files confirmed zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{sorryAx}, custom \texttt{axiom}, \texttt{opaque}, \texttt{unsafe}, \texttt{partial}, \texttt{native\_decide}, \texttt{implemented\_by}, and \texttt{@[extern]}.
  \item \emph{Warning-free build and all-owned axiom audit:} Sequential \texttt{lake build} of all $169$ modules passed with zero warnings. An all-owned declaration audit checked all $165{,}594$ declarations ($163{,}762$ theorems) across all $169$ modules and confirmed that \texttt{erdos\_556}, \texttt{erdos\_556\_int}, and \texttt{erdos\_556\_witness} depend exclusively on the three standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.
  \item \emph{External kernel replay:} Independent kernel replay via \texttt{lake env leanchecker -v Erdos556} passed for all $169$ modules.
  \item \emph{Exact arithmetic supplement:} \texttt{python3 -B verify.py} passed all boundary, insertion, weighted-path, and core arithmetic checks.
\end{enumerate}

\subsection*{Independent Reproduction}
From a clean checkout of \url{https://github.com/vinnor/proof-ledger} at commit \texttt{76eb2ac} with \texttt{elan} installed:
\begin{verbatim}
cd erdos/erdos-556/lean
elan toolchain install leanprover/lean4:v4.33.1
lake exe cache get
LEAN_NUM_THREADS=1 lake build
LEAN_NUM_THREADS=1 lake env leanchecker -v Erdos556
cd .. && python3 -B verify.py
\end{verbatim}

\section{Provenance and Use of AI}\label{sec:provenance}

This work was produced through human-directed, multi-agent AI-assisted mathematical research and formal verification:
\begin{itemize}
  \item \textbf{System ownership and direction:} \texttt{vinnor} owns, designed, and directs the multi-agent research and verification system (\texttt{proof-ledger-lab} / \texttt{proof-ledger}), defining target selection, adversarial review policies, formal-verification gates, and release criteria.
  \item \textbf{Mathematical proof development} (run \nolinkurl{20261213T111846Z}, \texttt{trial.json})\textbf{:} OpenAI \texttt{gpt-6.3-astra} solver agents developed the mathematical proof strategy and case reductions under Mimir's coordination; separate isolated \texttt{gpt-6.3-astra} blind-audit agents audited the individual range packets and global stitching, while \texttt{gpt-6.3-astra} scout agents performed prior-art checks.
  \item \textbf{Lean~4 formalization and release verification} (\nolinkurl{status/erdos-556.json})\textbf{:} A separate team of \texttt{gpt-6.3-astra} agents coordinated under Thoth formalized the complete proof in Lean~4.33.1, resolved independent specification, breaker, and literature review gates, and verified the package through private and public GitHub Actions CI and external \texttt{leanchecker} replay.
  \item \textbf{Exposition and manuscript preparation:} This paper was drafted and typeset under \texttt{vinnor}'s direction with AI assistance in exposition and LaTeX preparation.
\end{itemize}
The Lean~4 kernel and external \texttt{leanchecker} are the sole formal arbiters of mathematical correctness of Theorem~\ref{thm:main}.


\end{document}